\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.20in,textheight=8.88in,centering,headsep=16pt]{geometry}
\usepackage{amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{27,62,99}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={A holomorphic vertex operator algebra of central charge 32 and braiding reversal for F4 at level 4},
  pdfsubject={Draft for discussion and verification}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\FPdim}{\operatorname{FPdim}}
\newcommand{\rev}{\mathrm{rev}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\begin{document}
\markboth{A holomorphic vertex operator algebra of central charge 32}
         {Braiding reversal for $F_4$ at level 4}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries A holomorphic vertex operator algebra of central charge 32\\[4pt]
and braiding reversal for \boldmath$F_4$ at level 4\par}
\medskip
{\large Dmitri Nikshych \textup{(contributor)}\par}
\end{center}
\medskip
\hrule height .55pt
\smallskip
\vspace{1pt}\noindent\begin{minipage}{\textwidth}
\small
\noindent\textbf{Contributor's statement.}
This argument was obtained by ChatGPT in the course of my search for Witt
relations among braided fusion categories arising from affine Lie algebras
and quantum groups. I have not
verified the vertex operator algebra arguments and lack the expertise to do
so. I am making this construction available in the hope that specialists
will find it useful. Anyone interested is welcome to verify, correct and
develop it into an independent publication, with appropriate acknowledgment
of its origin. I am separately pursuing a purely categorical approach to the
braid-reversing equivalence.
\end{minipage}
\par\vspace{5pt}
\hrule height .55pt
\medskip
\begin{quotation}\small
\noindent\textsc{Abstract.}
We propose a construction of a strongly rational holomorphic vertex operator algebra of
central charge $32$ with weight-one Lie algebra $(F_4)_4\oplus(F_4)_4$.
It is a $\mathbb Z/2\mathbb Z$-orbifold of a holomorphic extension of
$L(F_4,2)^{\otimes 2}\otimes L(B_4,4)$. The twisted sector contributes
the spin representation of $B_4$ in degree one. The resulting extension
of $L(F_4,4)^{\otimes 2}$ gives a braid-reversing autoequivalence of
$\mathcal C(F_4,4)$ inducing the square of Gannon's fusion ring
automorphism. We also give a reverse orbifold argument for uniqueness.
\end{quotation}

\section{Introduction}\label{sec:intro}

Does there exist a strongly rational holomorphic vertex operator algebra
(VOA) of central charge $32$ whose weight-one Lie algebra consists of
two copies of $F_4$, both at level $4$? This is one of the four cases
left open by Ampagouni, Mason, and Mertens~\cite[Theorem~1(c) and Appendix~A, no.~372]{AMM} in their study of
balanced holomorphic VOAs.

A related question concerns the braided fusion category
$\mathcal C=\mathcal C(F_4,4)$ of representations of the simple affine
VOA $L(F_4,4)$. Gannon~\cite[\S3.8]{G} showed that the group of based
automorphisms of its fusion ring is cyclic of order $4$. Its unique
involution $\pi$ interchanges $\omega_4$ and $2\omega_1$, preserves the
$S$-matrix, and inverts the twists. Does $\pi$ lift to a braided
equivalence $\mathcal C\simeq\mathcal C^{\rev}$?

Edie-Michell~\cite[\S7]{EM2} pointed out a possible connection between
this question and the Drinfeld center of the extended Haagerup fusion
category. Morrison, Snyder, and Thurston~\cite[Remark~6.105]{MST}
explained how to obtain such an equivalence, assuming their quantum
sufficiency conjecture, by composing an equivalence in the quantum
exceptional series with its Galois conjugate.

To see the relation between the two questions, observe that each copy
of $L(F_4,4)$ has central charge $16$. By~\cite[Proposition~9]{AMM}
the two copies together generate a conformal subalgebra of the proposed
VOA. A holomorphic extension thus gives a Lagrangian algebra in
$\mathcal C\boxtimes\mathcal C$. Since $\mathcal C$ is completely
anisotropic, this algebra is the graph of a braid-reversing
autoequivalence. Conversely, such a graph gives the desired extension.
We make this correspondence explicit in Section~\ref{sec:graph}.

The idea is to obtain the two copies of $F_4$ in different ways.
One is the diagonal in two copies of $F_4$ at level $2$. For the other
we use the decomposition of $F_4$ as a $B_4$-module into the adjoint
representation and the $16$-dimensional spin representation. We first
construct a holomorphic VOA $W$ with
$W_1=(F_4)_2\oplus(F_4)_2\oplus(B_4)_4$. To lift the interchange of the
two level-two factors, we act on the simple current extension of
$L(B_4,4)$ used in constructing $W$. Its deck involution fixes $B_4$ pointwise but
changes the sign of the simple current. This accounts for the appearance
of the spin representation in the twisted module.

\begin{theorem}\label{th:main}
There exists a strongly rational holomorphic VOA $V$ of central charge
$32$ with $V_1=(F_4)_4\oplus(F_4)_4$. In particular,
$\mathcal C(F_4,4)$ admits a braid-reversing autoequivalence inducing
$\pi$ on the simple objects.
\end{theorem}

Section~\ref{sec:construction} gives the construction.
In Section~\ref{sec:unique} we recover $W$ and its involution from
an arbitrary $V$ as in Theorem~\ref{th:main}. This gives uniqueness
even over the ordered affine subalgebra.

The real difficulty of the argument lies in the VOA theory, particularly
in identifying the degree-one subspace of the twisted module. The
arithmetic is elementary and all the calculations can be done by hand.

\section{The affine extension and the braid-reversing equivalence}
\label{sec:graph}

We work over $\mathbb C$. A strongly rational VOA is simple,
self-contragredient, rational, $C_2$-cofinite and of CFT type.
It is holomorphic if its only irreducible module is itself.
We write $L(\mathfrak g,k)$ for the simple affine
VOA at positive integral level $k$, and
$\mathcal C(\mathfrak g,k)=\Rep L(\mathfrak g,k)$ with its usual positive
ribbon structure. The reverse braiding is $c^{\rev}_{X,Y}=c_{Y,X}^{-1}$.
Braided equivalences of these categories preserve the
canonical positive spherical structures. In particular a braid-reversing
equivalence inverts the twists.

We normalize long roots to have squared length $2$. Labels start at $0$
and are in increasing lexicographic order of the Bourbaki Dynkin
coordinates. The lowest conformal weight of the module labelled by
$\lambda$ is $h_\lambda=(\lambda,\lambda+2\rho)/(2(k+h^\vee))$.
For $F_4$ at level $k$ the Dynkin labels $(a,b,c,d)$ satisfy
$2a+3b+2c+d\leq k$. In orthonormal coordinates
\[
 \lambda=(a+2b+\tfrac32c+d,\ a+b+\tfrac12c,\ b+\tfrac12c,\ \tfrac12c),
 \qquad \rho=(11,5,3,1)/2 .
\]
At level $4$ denote the corresponding simples by $X_i$,
$0\leq i\leq15$. They are self-dual since $-1$ belongs to the Weyl group.
In this numbering the square of Gannon's permutation
$\pi_4$~\cite[\S3.8, p.~15]{G} is
\[
 \pi=(1\ 15)(3\ 9)(4\ 11)(5\ 8)(7\ 13)(12\ 14).
\]

\begin{lemma}\label{lem:anisotropy}
The category $\mathcal C$ is completely anisotropic. Any braid-reversing
autoequivalence of $\mathcal C$ induces $\pi$.
\end{lemma}
\begin{proof}
The values of $26h_i$ are
\[
 0,12,26,42,60,24,39,56,54,36,52,18,32,48,46,40 .
\]
A simple constituent of a connected \'etale algebra has trivial twist
and totally positive dimension~\cite[Corollary~3.11]{G2}. Besides the
unit, only $2\omega_4$ and $\omega_2+\omega_4$ have trivial twist.
Put $n_\ell(\lambda)=\sum_{\alpha>0}
\lfloor\ell(\lambda+\rho,\alpha)/13\rfloor$. By the Weyl sine product,
the sign of the conjugate of the dimension under
$\zeta_{52}\mapsto\zeta_{52}^{\ell}$, with $\zeta_n=e^{2\pi\mathrm i/n}$, is
$(-1)^{n_\ell(\lambda)-n_\ell(0)}$ for $\ell$ prime to $52$.
Grouping the positive roots as $e_i$, $e_i\pm e_j$ for $i<j$, and
$(e_1\pm e_2\pm e_3\pm e_4)/2$, we obtain, in this order,
\[
\begin{aligned}
 n_3(2\omega_4)-n_3(0)&=0+4+1=5,\\
 n_7(\omega_2+\omega_4)-n_7(0)&=3+12+6=21.
\end{aligned}
\]
Thus both labels are excluded.

The only label whose twist is inverse to that of $\omega_4$ is
$2\omega_1$. The orbit of $\omega_4$ under the group of based
automorphisms has length $4$~\cite[\S3.8]{G}. Thus the image of
$\omega_4$ determines the automorphism.
\end{proof}

We recall the extension results in the form needed below. Our base
VOAs are strongly rational, their nonvacuum simple modules have positive
conformal weights, and their module categories have the positive
spherical structure.
By~\cite[Theorem~3.2]{HKL}, conformal extensions of CFT type
correspond to connected commutative algebras of trivial twist.
For a simple extension the algebra is simple as a module over itself,
hence rigid by~\cite[Lemma~1.20]{KO}, since its twist is trivial and
its categorical dimension is positive. The bimodule splitting in the
proof of~\cite[Lemma~3.4]{KO} gives separability.
Conversely the regular module of a connected
\'etale algebra is simple. The resulting simple extension has positive energy and nonzero
categorical dimension over the base, so is strongly rational
by~\cite[Theorem~1.2(1)]{McR}. Its representation category is braided
equivalent to the category of local modules by~\cite[Theorem~3.4]{HKL}
and~\cite[Theorem~3.65 and Remark~3.67]{CKM1}. Thus the extension is
holomorphic precisely when the algebra is Lagrangian, by the dimension
formula~\cite[Corollary~3.32]{DMNO}.

\begin{proposition}\label{prop:graph}
Isomorphism classes of VOAs as in Theorem~\ref{th:main}, with a fixed
identification of the ordered affine subalgebra with $L(F_4,4)^{\otimes2}$,
correspond to braided equivalences $\mathcal C\to\mathcal C^{\rev}$
up to monoidal natural isomorphism. The underlying object of the
extension is $\bigoplus_i X_i\boxtimes X_{\pi(i)}$.
\end{proposition}
\begin{proof}
By~\cite[Corollary~4.3]{DM} the subalgebra generated by $V_1$
is $L(F_4,4)^{\otimes2}$. Its Sugawara central charge is
$2\cdot4\cdot52/13=32$, so
\cite[Proposition~9]{AMM} gives equality of the conformal vectors.
By Lemma~\ref{lem:anisotropy} the intersections of the Lagrangian
algebra with both factors are trivial. By~\cite[Lemma~3.5 and
Theorem~3.6]{DNO} it is the graph of a braid-reversing equivalence
between fusion subcategories of the two factors. Its dimension is
$\FPdim(\mathcal C)$, so these subcategories are the full factors.
The graph of $E$ has underlying object
$\bigoplus_i X_i\boxtimes E(X_i^*)$, giving the assertion.

Conversely, the graph of any such equivalence is Lagrangian and has
trivial twist. The numbers $h_i+h_{\pi(i)}$ are
\[
 0,2,2,3,3,3,3,4,3,3,4,3,3,4,3,2 .
\]
Thus only the vacuum summand contributes in degree one. Isomorphisms of
algebras correspond to isomorphisms of extensions over the fixed base,
which gives the stated correspondence.
\end{proof}

\section{The orbifold construction}\label{sec:construction}
Put
\[
 F=L(F_4,2),\qquad B=L(B_4,4),\qquad
 \mathcal F=\Rep(F),\quad
 \mathcal B=\Rep(B).
\]
We first construct a strongly rational holomorphic VOA $W$ and an
involution $g$ such that
\[
 W_1=(F_4)_2\oplus(F_4)_2\oplus(B_4)_4,\qquad
 g|_{W_1}(x,y,z)=(y,x,z).
\]
For this we need an extension of $B$ whose representation category
is braided equivalent to the reverse of $\mathcal F\boxtimes\mathcal F$
and whose automorphism induces the interchange of the two factors.

\subsection{Two braided equivalences}
Write $[\mathcal E]$ for the Witt class of a non-degenerate braided
fusion category $\mathcal E$ and $[(\mathfrak g)_k]$ for
$[\mathcal C(\mathfrak g,k)]$. We use the invariance of the Witt class
under passage to local modules and the uniqueness of the completely
anisotropic representative~\cite[Proposition~5.4 and Theorem~5.13]{DMNO}.
In particular, a conformal extension preserves the Witt class of the
representation category.

Put $\mathcal A=\mathcal C(A_1,9)_{\mathrm{ad}}$, the full even-label
subcategory. The simple current of label 9 has conformal weight $9/4$
and generates a non-degenerate semion category $\mathcal S$. Its centralizer
consists of the even labels, so $\mathcal C(A_1,9)\simeq\mathcal A\boxtimes
\mathcal S$. We first claim
\begin{equation}
  \mathcal F\simeq\mathcal A .
  \label{eq:f42-ad}
\end{equation}
See also~\cite[Corollary~10.5]{Lee} for this equivalence.
Consider the holomorphic VOA of central charge $24$ with weight-one
algebra $(A_8)_2\oplus(F_4)_2$~\cite[Table~2, D2a]{ELMS}.
For its orbifold construction with fixed Lie algebra $A_8\oplus B_4$,
see~\cite[Proposition~6.1, case~(3)]{EMS2}. A related construction
gives $(F_4)_6\oplus(A_2)_2$~\cite[Corollary~4.20 and Theorem~6.3]{LL}.
The affine subalgebra of the first VOA is conformal by the central charge
$24$ result recalled in~\cite[\S2]{ELMS}. Thus
$[\mathcal F]=-[(A_8)_2]$. The tensor representation of
$\mathfrak{sl}_9\oplus\mathfrak{sl}_2$ on
$\mathbb C^9\otimes\mathbb C^2$ has indices $2,9$. Its
level-one affine inclusion in $L(A_{17},1)$ is conformal. Indeed the
Sugawara charges add to $160/11+27/11=17$, and the coset stress tensor
of central charge zero in this unitary affine VOA has norm zero.
Thus $[(A_8)_2]+[(A_1)_9]=[(A_{17})_1]$. In the last category the
group is $\mathbb Z/18$ with quadratic form $q(t)=17t^2/36\pmod1$.
The isotropic subgroup $H=\langle6\rangle$ has
$H^\perp/H\cong\mathbb Z/2$ generated by the class of 9, of quadratic
value $1/4$. Thus $[(A_{17})_1]=[\mathcal S]$, and
$[\mathcal F]=[(A_1)_9]-[\mathcal S]=[\mathcal A]$.

The conformal weights of the five $F$-modules are $(0,6,13,12,9)/11$.
Thus in both $\mathcal F$ and $\mathcal A$ the nontrivial twist
exponents are $\{1,2,6,9\}/11$. Since a connected \'etale algebra
has trivial twist for the positive ribbon structure
\cite[Lemma~2.2.4]{Sch}, both categories are completely anisotropic.
This proves~\eqref{eq:f42-ad} by uniqueness of the completely
anisotropic representative. Comparing twists, we see that the labels
$0,1,2,3,4$ of $F$
go to the even labels $0,4,2,6,8$, respectively. Their dimensions are
pairwise distinct. The truncated $A_1$ fusion rule shows that the square
of each nonidentity even label contains label 2, which generates all
even labels. Thus $\mathcal F$ is simple and has no nonidentity
invertibles. It is not braided equivalent to $\mathcal F^{\rev}$, since the
dimensions force labels to remain fixed and the nontrivial twists are
nonreal. Hence $\mathcal F\boxtimes\mathcal F$ is completely anisotropic.
Indeed by~\cite[Theorem~3.6]{DNO} a nontrivial connected \'etale
algebra would require a braid-reversing equivalence between nontrivial
fusion subcategories of the two simple factors.

In $\mathcal B$ the simple current $J=4\omega_1$ has order two and
conformal weight two. Hence $J$ generates a Tannakian subcategory.
Put $R=\one\oplus J$ with its Tannakian regular algebra structure
and $U=B\oplus J$ for its VOA extension. The local category
$\mathcal D=\Rep(U)\simeq\mathcal B_R^0$ satisfies
\begin{equation}
 \mathcal D\simeq
 \mathcal F^{\rev}\boxtimes\mathcal F^{\rev}.
 \label{eq:b44-quotient}
\end{equation}
In view of~\eqref{eq:f42-ad}, this is the case $n=4$ of a result of
Schopieray~\cite[Lemma~3]{Sch2}. See also his Note~2
and~\cite[Conjecture~6.2]{EJP}. Here we use the tensor product of the
vector representations of $\mathfrak{so}_9$ and $\mathfrak{so}_4$,
which gives the conformal inclusion
\[
 (B_4)_4\oplus(A_1)_9\oplus(A_1)_9\subset(D_{18})_1 .
\]
The forms $\tfrac12\operatorname{Tr}_{\mathrm{vec}}$ restrict with factors
4 and 9. On each $\mathfrak{sl}_2$ of $\mathfrak{so}_4$ the normalized
form restricts with factor one because $\mathbb C^4=\mathbb C^2\otimes
\mathbb C^2$. The charges add to $(144+27+27)/11=18$, so conformality follows
by the same unitarity argument as above.
Both level-one $D_{18}$ spinors have twist $\mathrm i$, and their tensor product is the
vector of twist $-1$. They generate two mutually centralizing semions.
Consequently
$[\mathcal B_R^0]=[\mathcal B]=2[\mathcal S]-2[(A_1)_9]=-2[\mathcal F]$.

It remains to compare dimensions. For $B$ we have
$k+h^\vee=11$ and $|P/Q^\vee|=4$, where $P$ is the weight lattice
and $Q^\vee$ the coroot lattice. The Weyl denominator formula gives
\[
 S_{00}(B)=\frac1{242}\prod_{\alpha>0}
                  2\sin\!\left(\frac{\pi(\rho_B,\alpha)}{11}\right).
\]
Write $x=\pi/11$ and $u_j=2\sin(jx)$. From
$\rho_{B}=(7,5,3,1)/2$ the long-root product is
$(\prod_{j=1}^5u_j)^2u_1u_2=11u_1u_2$.
The short-root product is $\prod_{j=2}^5 2\cos(jx)=1/(2\cos x)$,
since $\prod_{j=1}^5 2\cos(jx)=\prod_{j=1}^5u_{2j}/u_j=1$.
It follows that $S_{00}(B)=2\sin^2(x)/11$.
Equation~\eqref{eq:f42-ad} gives $S_{00}(F)=2\sin(x)/\sqrt{11}$ from the
$A_1$ sine matrix and the dimension-two semion factor. Consequently
\begin{equation}\label{eq:dimension}
 2S_{00}(B)=S_{00}(F)^2,\qquad
 \FPdim(\mathcal B_R^0)
 =\FPdim(\mathcal B)/4
 =\FPdim(\mathcal F)^2.
\end{equation}
Taking the local category of a maximal connected \'etale algebra in
$\mathcal D$ gives its completely anisotropic representative, already
identified as $(\mathcal F\boxtimes\mathcal F)^{\rev}$.
By~\eqref{eq:dimension}, passage to this representative does
not lower the dimension. Hence the maximal algebra is the unit. This proves \eqref{eq:b44-quotient}.

\subsection{The deck transformation}\label{sec:deck}
The extension $U$ has a deck involution $d$ acting by $+1$ on $B$ and
$-1$ on $J$. Write $d_*$ for pullback of modules. The weight of $B$
with Dynkin labels $a=(a_1,a_2,a_3,a_4)$ has $j$th orthonormal
coordinate $a_4/2+\sum_{i=j}^3a_i$. The only nontrivial simple current
is $J$. It replaces $a_1$ by $4-a_1-2a_2-2a_3-a_4$ and has monodromy
$(-1)^{a_4}$ with $a$~\cite[(2.2b) and \S3.2]{G}. In particular
$(S_B)_{Ja,b}=(-1)^{b_4}(S_B)_{a,b}$. We call an orbit neutral if
$a_4$ is even.

For a neutral simple $M$ the free module $R\otimes M$ is local and
its endomorphism space is isomorphic to
$\operatorname{Hom}_{\mathcal B}(M,M\oplus J\otimes M)$.
Thus a free neutral orbit gives one simple local module, fixed by $d_*$,
whose restriction is the sum of the orbit terms. A fixed label gives
two simples, each restricting to $M$. In this case the two actions of
$J$ differ by sign, since $J\otimes M\to M$ is unique up to a scalar
and the multiplication of $R$ fixes the square of that scalar.
Pullback by $d$ exchanges the two actions. Conversely, locality forces
each constituent to have trivial monodromy with $J$, since the
$J$-action is invertible. Thus the list is exhaustive by adjunction.

There are five free neutral orbits, ten fixed neutral labels and five
free nonneutral orbits. Indeed $a_1+2a_2+2a_3+a_4\leq4$ gives $20$
labels with even $a_4$ and $10$ with odd $a_4$. The fixed labels
satisfy $2(a_1+a_2+a_3)+a_4=4$. In particular $d_*$ acts nontrivially
on the simples of $\mathcal D$.

We claim that $d_*$ exchanges the two factors of \eqref{eq:b44-quotient}.
They are the only proper nontrivial fusion subcategories.
Indeed, if a subcategory contains a simple $X\boxtimes Y$ with both
factors nontrivial, its product with its dual contains nontrivial
pure simples of both factors, since neither $X$ nor $Y$ is invertible.
Simplicity then forces the entire product. The same conclusion holds
if it contains nontrivial pure simples in each factor.
A braided equivalence preserving each factor induces the identity on
its simple labels, since their dimensions are distinct. It would fix
every simple of $\mathcal D$, contrary to the exchange at a split label.

Denote one of the factors by $\mathcal D_1$ and choose a braided
equivalence $e:\mathcal F^{\rev}\to\mathcal D_1$
onto this factor. Identify the second via $d_*e$, and form
\[
 E(X,Y)=e(X)\otimes d_*e(Y).
\]
Since the two images centralize each other, this defines the braided
equivalence in~\eqref{eq:b44-quotient}. For the interchange $t(X,Y)=(Y,X)$
we have a braided monoidal isomorphism $d_* E\cong E t$. Indeed
$d_*^2\cong\id$ by pullback along the involution $d$.
After using this identity, the comparison interchanges one object
from each centralizing factor by the braiding. The hexagon identities imply
monoidality. The double interchange is the identity.
Thus no choice of a trivialization of an object-fixing
autoequivalence of $\mathcal F$ is needed here.

\subsection{Lifting the involution to the holomorphic extension}
Set $\mathcal Q=\mathcal F\boxtimes\mathcal F$. Over the base VOA
$A=F\otimes F\otimes U$, take the connected \'etale graph algebra
\[
 L_E=\bigoplus_{X\in\Irr(\mathcal Q)}
                    X\boxtimes E(X^*) .
\]
This is the image under $\id\boxtimes E$ of the canonical Lagrangian
algebra $I(\one)$ in $\mathcal Q\boxtimes\mathcal Q^{\rev}\simeq
Z(\mathcal Q)$, where $I$ is the right adjoint of the forgetful functor
$Z(\mathcal Q)\to\mathcal Q$. Its local modules form $\mathrm{Vec}$.

The nonvacuum simple $U$-modules have positive conformal weights.
Indeed, a simple $U$-module containing the $B$-vacuum on restriction
receives a nonzero map from the free module $U$ by adjunction, and
thus is $U$ itself. The extension results of Section~\ref{sec:graph}
apply first to $B\subset U$ and then to $L_E$ over $A$, since
both algebras have trivial twist. They give a strongly rational
holomorphic VOA $W$ of central charge $2(104/11)+144/11=32$.

Let $t_0$ be the VOA automorphism of $A$ exchanging the two copies
of $F$ and acting by $d$ on $U$. Transport by $t_0$ takes $L_E$ to the graph of
$d_*Et^{-1}\cong E$, hence to an isomorphic algebra
by~\cite[Theorem~3.6]{DNO}. Twisting the inclusion
$A\hookrightarrow W$ by $t_0$ and using the extension--algebra
correspondence now gives an automorphism $g$ of $W$ restricting to
$t_0$. Indeed the algebra isomorphism preserves the unit and the
intertwining operator defining the vertex operation on $W$.

\begin{lemma}\label{lem:lift}
The only automorphism of $W$ fixing $A$ pointwise is the identity.
In particular $g$ is the unique lift of $t_0$ and has order two.
\end{lemma}
\begin{proof}
An automorphism fixing $A$ pointwise acts by a scalar $s_X$ on each graph
summand, since it has multiplicity one. The multiplication of the
canonical graph algebra has a nonzero component from the $X$ and $Y$
summands to the $Z$ summand whenever $N_{XY}^Z>0$
by~\cite[Corollary~1.2]{CKM2}. Thus $s_Xs_Y=s_Z$ for every such triple.
In either even $A_1$ factor the square of label $2$ contains $0$ and
$2$, forcing $s_2=1$. This label generates the factor, so all $s_X=1$
on the product. Now $g^2$ fixes $A$ and $g$ restricts to a
nonidentity involution there.
\end{proof}

\subsection{Branching over the affine subalgebra}\label{sec:branch}
We give the restriction of $W$ to $F\otimes F\otimes B$ up to exchange
of the two $F$ factors. For $i<j$ the same $B$-module occurs in both
orders with opposite $J$-actions. For $i=j$ we list the two terms of
the restriction to $B$.
\[
\begin{array}{c|cccccccc}
(i,j)&00&01&02&03&04&11&12&13\\ \hline
 b&0,29&13&22&8&4&2,24&18&16\\
 h_{\min}&0&2&2&3&3&2&3&3\\[3pt]\hline
(i,j)&14&22&23&24&33&34&44&\\ \hline
 b&12&9,26&11&7&5,25&20&14,27&\\
 h_{\min}&3&3&4&4&3&3&2&
\end{array}
\]
Here $h_{\min}$ is the least conformal weight in the indicated summands.
By the action of the deck involution the neutral orbit of $b$
has size two for $i=j$ and size one for $i\ne j$. Among orbits of
the given size the condition $h_F(i)+h_F(j)+h_B(b)\in\mathbb Z$
determines the orbit uniquely.
For the five free neutral orbits, ordered by their smaller label
$0,2,5,9,14$, the residues of $11h_B$ modulo $11$ are $0,10,9,7,4$.
For the fixed labels $4,7,8,11,12,13,16,18,20,22$ they are
$2,0,10,8,7,5,4,3,1,9$.

The second label in the vacuum orbit is
$J$, of conformal weight two. Thus $W_1$ consists of the affine
currents alone, and
\[
 W_1=(F_4)_2\oplus(F_4)_2\oplus(B_4)_4,\qquad
 (W_1)^g=(F_4)_4\oplus(B_4)_4 .
\]
The first ideal of $(W_1)^g$ is diagonal.

\subsection{The twisted module}\label{sec:twisted}
We compute the restriction of the unique irreducible $g$-twisted
$W$-module $W(g)$ to $F\otimes F\otimes B$. On this subalgebra $g$
acts by transposition of the two copies of $F$. Write $T_a$ for the
transposition-twisted module associated with the $F$-module of label
$a$, and $B_b$ for the simple $B$-module of label $b$.
Existence and uniqueness of $W(g)$ follow by~\cite[Theorem~10.3]{DLM}.
Its restriction is admissible since the conformal vectors agree.
By~\cite[Theorem~4.4]{BDM}, $F^{\otimes2}$ is rational for the
transposition. Since $B$ is rational, \cite[Proposition~6.2 and the
proof of Theorem~3.9(3)]{BDM} give
\[
 W(g)\big|_{F\otimes F\otimes B}
    \cong \bigoplus_{a,b} M_{ab}\,T_a\otimes B_b,\qquad
 h(T_a)=\frac{c_F}{16}+\frac{h_F(a)}2
       =\frac{13}{22}+\frac{h_F(a)}2 .
\]
In particular $W(g)$ has positive lowest weight. The same is true
of the $(-1)$-eigenspace of $g$ in $W$, since the vacuum is fixed.

Write $S_F,S_B$ for the normalized $S$-matrices. The five diagonal
summands in Section~\ref{sec:branch} correspond to $B$-modules
$B_{r_i}\oplus B_{Jr_i}$, where $r=(0,2,9,5,14)$. On the summand
with label $r_i$, the involution acts by the interchange of the
two copies of the $i$th $F$-module times a sign $\epsilon_i$.
On the summand with label $Jr_i$ the sign is $-\epsilon_i$, since
the $J$-field interchanges these summands and $d$ negates this field.
We have $\epsilon_0=1$. Off the diagonal the summands are interchanged
in pairs. Thus the character with insertion of $g$ is
\[
 \sum_i\epsilon_i\chi_i^F(2\tau)
   \bigl(\chi^B_{r_i}(\tau)-\chi^B_{Jr_i}(\tau)\bigr).
\]

\begin{lemma}\label{lem:twisted}
The multiplicities $M_{ab}$ vanish on the neutral orbits. For the
representatives $b$ in $s=(1,3,6,10,15)$ of the five other orbits,
\begin{equation}\label{eq:twined}
 M_{ab}=M_{a,Jb}=2\sum_i(S_F)_{ia}\epsilon_i(S_B)_{r_i b}.
\end{equation}
\end{lemma}
\begin{proof}
To justify the $S$-transformation of the preceding expression
without assuming linear independence of characters, consider the
conformal inclusion
\[
 L=(F\otimes F)^{\mathrm{swap}}\otimes B\ \subset\ W^g .
\]
Both fixed-point VOAs are strongly rational by~\cite[Corollary~5.25]{CM}.
The positivity hypothesis of~\cite[\S2]{DRX} holds for the interchange
by the formula for $h(T_a)$ and positivity on the nonvacuum
$F$-modules.

For the branching matrix $D$ of restriction from $W^g$ to $L$, with
rows indexed by the simple $L$-modules, we have
$S_LD=DS_{W^g}$, cf.~\cite[Theorem~4.5]{KO}. Indeed, restrict
the torus one-point functions of $W^g$ to insertions from $L$.
Their column vector is $D^{\mathrm t}$ times the corresponding vector
for $L$. Since the conformal vectors agree, applying the modular
transformation $S$ on either side gives the same weight factor.
The $L$ one-point functions are linearly independent as functions of
the insertion and $\tau$ by~\cite[Theorem~8.7]{DLM}, applied to the
identity pair. Thus
$S_{W^g}D^{\mathrm t}=D^{\mathrm t}S_L$
by~\cite[\S3, Theorem~3.2]{DRX}. Transpose and use symmetry.

Let $e_{00},e_{01}$ denote the classes of the two eigenspaces in
$W$, with $e_{00}$ the vacuum, and $e_{10},e_{11}$ the two classes
coming from $W(g)$. We have
\[
 S_{W^g}(e_{00}-e_{01})=e_{10}+e_{11}
\]
since~\cite[Propositions~5.4 and~5.5]{EMS} give
$S_{(0,j),(k,l)}=\tfrac12(-1)^{jk}$ independently of the type.
On restriction to $L$ the
off-diagonal terms in the difference cancel. Each diagonal term is
$\epsilon_i$ times
\[
 \bigl([(i,i)_+]-[(i,i)_-]\bigr)
       \otimes \bigl([B_{r_i}]-[B_{Jr_i}]\bigr),
\]
where the subscripts indicate the two eigenspaces of the interchange.
By~\cite[Theorem~6.8(1)]{DRX}, the $S$-entries from $(i,i)_+$ and
$(i,i)_-$ to either twisted simple $(a,\pm)$ are
$\tfrac12(S_F)_{ia}$ and $-\tfrac12(S_F)_{ia}$, respectively.
The difference of the two $B$-entries is
$(1-(-1)^{b_4})(S_B)_{r_i b}$, where $b_4$ is the last Dynkin
coordinate of $b$. Since $r_i$ is neutral this is unchanged on
replacing $b$ by $Jb$. The coefficient of either $(a,\pm)\otimes B_b$
in $D(e_{10}+e_{11})$ is $M_{ab}$, as $T_a$ restricts to the sum
of its two eigenspaces. This proves~\eqref{eq:twined}.
\end{proof}

\subsection{The spin representation in degree one}\label{sec:spin}
Restrict the columns of $M$ to $s$. The
simple current relation for $S_B$ shows that $S_B$ maps the span of
the five vectors $(e_{r_i}-e_{Jr_i})/\sqrt2$ onto the span of the
five vectors $(e_b+e_{Jb})/\sqrt2$, $b\in s$. Hence $2S_B[r,s]$ is
orthogonal. By~\eqref{eq:twined} so is $M$. Since the multiplicities
are nonnegative integers, $M$ is a permutation matrix. Write $b(a)$ for
the unique $b\in s$ such that $M_{ab}=1$.

The conformal weights determine this permutation. Indeed, the weights of
$W(g)$ are congruent modulo $\tfrac12\mathbb Z$, since the twisted
modes shift weights by half-integers and $W(g)$ is irreducible.
Thus $22h_B(b(a))$ differs from $-22h(T_a)$ by a constant modulo $11$.
For $a=0,\ldots,4$ and $b$ in the order of $s$ we have
\[
 \bigl(-22h(T_a)\bigr)_a\equiv(9,3,7,8,0),\qquad
 \bigl(22h_B(b)\bigr)_{b\in s}\equiv(9,0,8,3,7)\pmod {11}.
\]
The sums agree, so five times the constant is zero modulo $11$.
Hence the constant is zero and $(b(0),\ldots,b(4))=(1,10,15,6,3)$.

\newpage
This also determines the signs. Since $b(0)=1$, multiplying
\eqref{eq:twined} on the left by $S_F$ gives
$(S_F)_{i0}=2\epsilon_i(S_B)_{r_i,1}$. The weights of the
spin representation of $B_4$ (label $1$) are $(\pm e_1\pm e_2\pm e_3\pm e_4)/2$,
each of multiplicity one. Hence by~\cite[(2.1b)]{G},
\[
 \frac{(S_B)_{r_i,1}}{(S_B)_{r_i,0}}
 =\prod_{j=1}^4 2\cos\!\left(\frac{\pi(r_i+\rho_B,e_j)}{11}\right)>0,
\]
since the coordinates of $r_i+\rho_B$ lie between $1/2$ and $9/2$.
Thus $\epsilon_i=1$ for all $i$.

\par\noindent\begin{minipage}{\linewidth}
The lowest weights of the twisted summands are as follows.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
$a$ & $b$ & $Jb$ & $h(T_a)+h_B(b)$ & $h(T_a)+h_B(Jb)$\\
\midrule
$0$ & $1$  & $28$ & $1$   & $5/2$\\
$1$ & $10$ & $21$ & $2$   & $5/2$\\
$2$ & $15$ & $23$ & $2$   & $5/2$\\
$3$ & $6$  & $19$ & $5/2$ & $3$\\
$4$ & $3$  & $17$ & $5/2$ & $3$\\
\bottomrule
\end{tabular}
\end{center}
\end{minipage}
\par\smallskip\noindent
Only the first row contributes in degree one. The lowest space of
$T_0$ is the vacuum line of $F$. The label $1$ of $B$ is $\omega_4$,
with conformal weight $9/22$ and lowest space the spin representation
$\Sigma$ of dimension $16$. Thus $W(g)$ has lowest weight
$13/22+9/22=1$ and $W(g)_1$ is the $(F_4\oplus B_4)$-module
$\one\boxtimes\Sigma$.

\begin{proof}[Proof of Theorem~\ref{th:main}]
The type of $g$ is $4h(W(g))\bmod 2$~\cite[\S5]{EMS}.
Since the lowest weight of $W(g)$ is $1$, the type is zero. All three nonvacuum simple $W^g$-modules have positive lowest
weights. By~\cite[Theorem~5.16]{EMS} the integral-weight orbifold
\[
 V=W^{\mathrm{orb}(g)}
   = W^g\oplus\bigoplus_{n\in\mathbb Z} W(g)_n
\]
is strongly rational and holomorphic, of central charge $32$.

By~\cite[Corollary~4.3]{DM} the Lie algebra $V_1$ is reductive.
The diagonal $F_4$ commutes with $B_4$ and $\Sigma$. Its centralizer
is the direct sum of the adjoint and spin representations of $B_4$.
It has zero center and is simple. Indeed a decomposition into nonzero
ideals would put these two nonisomorphic irreducible $B_4$-modules
in different ideals, contradicting the action of $B_4$ on $\Sigma$.
The centralizer is therefore of type $F_4$, by its dimension $52$.

The embedding $B_4\subset F_4$ has index one. The trace indices of the
adjoint and spin representations of $B_4$ are $14$ and
$16\cdot9/36=4$, whose sum is $2h^\vee(F_4)=18$. Thus the second
$F_4$ has level $4$, as does the diagonal copy. The assertion about
braiding reversal now follows from Proposition~\ref{prop:graph}.
\end{proof}

\section{Uniqueness by the reverse orbifold}\label{sec:unique}

\begin{theorem}\label{th:uniq}
The strongly rational holomorphic VOA of central charge $32$ with
weight-one Lie algebra $(F_4)_4\oplus(F_4)_4$ is unique up to
isomorphism. It is also unique as an extension of the fixed ordered
affine subalgebra $L(F_4,4)^{\otimes2}$.
\end{theorem}

We use the reverse orbifold method of Lam and Shimakura~\cite[\S4]{LS}.
We first identify the Lie algebra in degree one of the reverse
orbifold, then determine the VOA together with its dual involution.

\subsection{The inner involution}
Let $V$ be as in Theorem~\ref{th:uniq}. By Proposition~\ref{prop:graph}
its decomposition over the ordered affine subalgebra is known.
In the Cartan subalgebra of the second ideal, using the usual
orthonormal coordinates and identifying the Cartan with its dual, put
$s=e_1=\omega_4$ and $k=\exp(2\pi\mathrm i\,s(0))$. The pairing with
$s$ is half-integral on the weight lattice of $F_4$, and is nonintegral
on the half-sum roots. Thus $k$ is an involution of $V$. The roots
of the fixed subalgebra in the second ideal are
$\pm e_a$ and $\pm e_a\pm e_b$ for $a\ne b$, so
$(V_1)^k=(F_4)_4\oplus(B_4)_4$.

Li's $\Delta$-operator applied to the vacuum module gives a weak
$k$-twisted module $V(k)$ on the vector space $V$~\cite[Proposition~5.4]{Li}.
The inverse change uses $-s$. Thus $V(k)$ is irreducible and
is the only irreducible weak $k$-twisted module up to isomorphism,
since $V$ is regular and holomorphic. By~\cite[Proposition~2.5 and (2.1)]{LS} the new grading
operator is $L_0+s(0)+2$, since $(s,s)=1$ and the level is $4$.

The lowest weight in the summand $(\lambda,\mu)$ is
\[
 h_\lambda+h_\mu+2-(\mu,e_1).
\]
Indeed every negative affine mode of degree $n\ge1$ has shifted increment
at least $n-1$, and $-\mu$ minimizes the finite ground weights
as $s$ is dominant and $w_0=-1$, cf.~\cite[Lemma~2.7]{LS}.
For $\lambda$ in our order and $\mu=\pi(\lambda)$ the minima are
\[
 2,2,2,3,4,2,5/2,3,7/2,2,3,1,5/2,5/2,3,3.
\]
The shifted grading is therefore bounded below and takes values in
$1+\tfrac12\mathbb Z_{\geq0}$. This makes $V(k)$ admissible.
It is an ordinary twisted module by $k$-rationality
\cite[Corollary~5.26]{CM} and~\cite[Theorem~2.6(1)]{DRX}.
Only $(\omega_1,4\omega_4)$ contributes at weight one.

The shifted top for $\mu=4e_1$ is one-dimensional. On its ordinary
horizontal top the minimum occurs on the single extremal line of weight
$-4e_1$. Indeed all finite weights lie in the convex hull of a Weyl orbit on the
sphere of radius four. Equality of the first coordinate with $-4$
forces precisely that weight, which is extremal of multiplicity one.
The PBW descendants of shifted increment zero could only come from
$x_{-\alpha}(-1)$ with $(\alpha,e_1)=1$. But $x_\alpha(1)$ kills this
extremal vector, and its real affine coroot for the pair
$x_\alpha(1),x_{-\alpha}(-1)$ acts by
\[
 \frac{2(-4e_1,\alpha)+2\cdot4}{(\alpha,\alpha)}=0.
\]
Integrability of this $\mathfrak{sl}_2$ forces the lowering operator to
kill it too. Thus the one-dimensional top is trivial under the fixed
$B_4$. The unshifted factor contributes its $52$-dimensional adjoint representation.
The lowest weight is $1$, so $k$ has type zero. As in
Section~\ref{sec:twisted}, the positivity condition holds. Thus
$W'=V^{\mathrm{orb}(k)}$ is strongly rational and holomorphic
by~\cite[Theorem~5.16]{EMS}. Write $g'$ for the dual involution.
It is $+1$ on $V^k$ and $-1$ on the integral part of $V(k)$.

\subsection{The weight-one algebra of the reverse orbifold}
The copy of $B_4$ commutes with the original $F_4$ and the new
adjoint module, so it is an ideal in $W'_1$. Its centralizer,
as a module for the fixed $F_4$, is the sum of two adjoint modules.
It is semisimple by reductivity~\cite[Corollary~4.3]{DM} and the
absence of trivial summands. Every simple ideal of this centralizer
receives an injective projection of the fixed $F_4$, since a zero
projection would make the whole ideal trivial under it. No complex
simple Lie algebra has dimension $104$. Thus there are two simple
ideals, both projections are isomorphisms, and the fixed $F_4$ is
diagonal. If $g'$ preserved the two ideals it would fix both pointwise,
by surjectivity of these projections. Hence it exchanges them.
Their levels are equal and sum to $4$. We have proved that
\[
 W'_1=(F_4)_2\oplus(F_4)_2\oplus(B_4)_4 .
\]
Identify the two level-two factors by $g'$. Its restriction to
$F\otimes F\otimes B$ is the exchange on the first two factors and
the identity on the third. This affine subalgebra is conformal
by~\cite[Proposition~9]{AMM}, since its central charge is $32$.

\subsection{Identification of the pair}
\begin{lemma}\label{lem:pair}
There is an isomorphism $(W',g')\simeq (W,g)$ inducing the chosen
identification on $F\otimes F\otimes B$.
\end{lemma}
\begin{proof}
Apply~\cite[Lemma~3.5 and Theorem~3.6]{DNO} to the Lagrangian
algebra of $W'$ in $\mathcal Q\boxtimes\mathcal B$, where
$\mathcal Q=\mathcal F\boxtimes\mathcal F$. Its intersection with
$\mathcal Q$ is trivial by complete anisotropy. Let $R'$ be its
intersection with $\mathcal B$, and set $a=\FPdim(\mathcal Q)$
and $r=\FPdim(R')$. We have $\FPdim(\mathcal B)=4a$
by~\eqref{eq:dimension}. If $f$ is the common dimension of the
matched fusion subcategories of $\mathcal Q$ and $\mathcal B_{R'}^0$,
then
\[
 rf=2a,\qquad f\leq a,\qquad f\leq 4a/r^2 .
\]
The two bounds give $r\geq2$ and $r\leq2$, respectively. Thus $r=2$
and $f=a$, so the equivalence is between the full local categories.

The complement of $\one$ in $R'$ has dimension $1$ and hence is
$J$ by Section~\ref{sec:deck}. Thus
$R'=\one\oplus J$ up to isomorphism. Its multiplication is unique up
to isomorphism, since the nonzero map $J\otimes J\to\one$ is unique
up to a scalar which can be absorbed by rescaling $J$. We may therefore
identify the part of $W'$ paired with the $F\otimes F$ vacuum with $U$
over $B$. Over $A=F\otimes F\otimes U$, the extension is the graph
of a braided equivalence $E'\colon\mathcal Q^{\rev}\to\mathcal D$.

The restriction of $g'$ to $U$ fixes $B$ and acts on $J$ by a scalar
of square one. If this scalar were $+1$, exchanging the two $F$ factors
would carry the graph summand indexed by $(i,j)$, $i\ne j$, to a
summand with the same $U$-module and indices $(j,i)$. This contradicts
the injectivity of $E'$ on simple classes. Thus $g'$ acts by $t_0$ on
$A$.

Every braided autoequivalence of
$\mathcal F\simeq\mathcal C(A_1,9)_{\mathrm{ad}}$ is isomorphic to the
identity by~\cite[Lemma~4.6]{EM1}, with $2N=10$. Consequently
every braided autoequivalence of $\mathcal Q$ is isomorphic to the
identity or the interchange. Indeed, it permutes the two factors
as shown in Section~\ref{sec:deck}. A braided tensor functor on their
product is determined up to isomorphism by its restrictions, since
its tensor structure identifies the image of $X\boxtimes Y$ with the
product of the images of $X\boxtimes\one$ and $\one\boxtimes Y$, and
braidedness fixes the interchange of these two images.

It follows that $E'$ is isomorphic to $E$ or to $Et\cong d_*E$,
where $t$ denotes the interchange. In the second case change the
identification of $U$ by $d$. This fixes $B$ and commutes with $t_0$.
The graph algebra isomorphism gives an isomorphism $W'\to W$ which
intertwines $g'$ and $g$ on $A$. By Lemma~\ref{lem:lift} it
intertwines them on all of $W'$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:uniq}]
Cyclic orbifold duality~\cite[pp.~20--21]{EMS},
\cite[Corollary~4.4]{LS} recovers $V$ from $(W',g')$.
We check that the isomorphism of Lemma~\ref{lem:pair} gives the
required isomorphism over the ordered affine subalgebra.

The induced isomorphism $V^k=(W')^{g'}\to W^g$ identifies the simple
currents giving the extensions $W'$ and $W$. In the fusion group of
the fixed VOA there are exactly two nonidentity elements of trivial
twist by~\cite[Theorem~5.13]{EMS}. Thus the other such element, giving
$V$, goes to the one giving $W^{\mathrm{orb}(g)}$. An isomorphism of
the corresponding modules can be rescaled to agree with the two
multiplications, since the product of the simple current with itself
is the vacuum and the two nonzero maps differ by a scalar. Taking a
square root of this scalar gives the required extension of the
fixed-point isomorphism.

In degree one this isomorphism identifies the copies of $F_4$ in the
two fixed Lie algebras. Their centralizers are the second $F_4$ ideals,
which contain $B_4$.
Thus the ordering is preserved. Every automorphism of $F_4$
is inner and lifts to the target VOA by products of exponentials of
weight-one zero modes. Composing with such lifts in the two factors
makes the isomorphism the identity on the prescribed affine generators.
\end{proof}

\begin{corollary}
The braid-reversing autoequivalence of $\mathcal C$ is unique up to
monoidal natural isomorphism and
$\operatorname{Aut}^{\mathrm{br}}_{\otimes}(\mathcal C)=1$.
For any such equivalence $E$ there is a unique monoidal natural
isomorphism $\alpha\colon E^2\to\id_{\mathcal C}$, and
$\alpha E=E\alpha$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:graph} and Theorem~\ref{th:uniq}.
Composition with a fixed reversal identifies the isomorphism classes
of braided autoequivalences with those of reversals. In particular
$E^2\cong\id_{\mathcal C}$, where we view $E$ as a tensor
autoequivalence of the underlying fusion category. Since $\mathcal C$
is non-degenerate, the group of monoidal automorphisms of
$\id_{\mathcal C}$ is isomorphic to the group of isomorphism classes
of invertible objects of $\mathcal C$~\cite[Lemma~3.31(iii)]{DGNO}. The latter group is
trivial by~\cite[\S3.8]{G}.
This proves uniqueness of $\alpha$. The two isomorphisms
$E^3\to E$ coincide for the same reason.
\end{proof}

\end{document}